\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs,fancyhdr}
\definecolor{navy}{HTML}{143449}
\definecolor{jade}{HTML}{006660}
\usepackage[colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade]{hyperref}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}

\newcommand{\result}[1]{\par\medskip\noindent\textcolor{jade}{\bfseries #1}\enspace}
\hypersetup{pdftitle={Constant competitive ratios for online machine minimization and power-down scheduling},pdfauthor={Daniel Cahill}}
\begin{document}
\thispagestyle{empty}
\noindent{\small\bfseries\color{jade}SCHEDULING THEORY \quad / \quad RESEARCH MANUSCRIPT}\par
\vspace{8mm}
{\noindent\color{navy}\LARGE\bfseries Constant competitive ratios for online machine\\[4pt]minimization and power-down scheduling\par}
\vspace{5mm}
\noindent Daniel Cahill \hfill 28 December 2026\par
\smallskip\hrule\vspace{5mm}
\noindent\textbf{Abstract.}
We give a deterministic online rule for slotted, migratory scheduling with arbitrary processing requirements. For jobs occupying at least half their windows it uses at most $17m$ processors whenever $m$ suffice offline and this upper bound is supplied. The rule inserts jobs in reverse release order and tracks how much admitting the current slot changes a supermodular maximum at different prices. The increments bound simultaneous service. A separate potential bounds the number of skipped slots for each job. With standard reductions, the peak is at most $324$ times optimal and energy at most $2920$ times optimal, uniformly over wake-up prices and without advance knowledge of the horizon.
\section{Model and result}
For a finite set of named jobs with nonnegative integral release $r_j$, exclusive integral deadline $d_j$, and integer demand $1\le p_j\le w_j=d_j-r_j$, put $s_j=w_j-p_j$ and $W_j=[r_j,d_j)\cap\mathbb Z$. Names distinguish copies and can be assigned in order of revelation with canonical ties. Before slot $t$ we see the entire batch released at $t$. A dispatch chooses a set of eligible jobs. Each receives one unit on a distinct unit-speed processor that slot, allowing preemption and migration but no parallel execution of a job. The minimum feasible peak is $m^*$. There is an unlimited supply of identical processors. A powered action also specifies a count of powered processors covering the chosen jobs. With initially off processors, area $R$ and number $U$ of maximal powered runs, the cost is $R+qU$ for real $q\ge0$. Equivalently, rank the powered processors from one up to the powered count at each slot. This realizes the minimum possible number of starts for the count trace, namely the sum of positive increases from initial zero. Shutdown is free. We write $\mathrm{OPT}$ for minimum feasible offline energy.

\begin{thm}\label{main}
A deterministic online machine policy has peak at most $324m^*$. A deterministic online powered policy, given $q$ at the start, has energy at most $2920$ times the cost of every feasible offline powered schedule. Both deliver exactly every demand. Neither needs a horizon or a peak estimate. There is no additive error, and the empty input costs zero.
\end{thm}
This gives an affirmative answer to the unrestricted online question in \cite[\S8]{bid} and resolves the slotted version of the machine question in \cite[\S6]{im}. The doubly logarithmic algorithm in \cite[Theorem~6]{bid} divides intermediate relative slacks into separate bands. Our rule handles every dense job in one pool. We use the forward transfer of \cite[Theorem~2]{bid} for energy. Its converse, Theorem~5, is unnecessary here.
\newpage
\section{A scaled forced-work inequality}
First suppose a positive integer $m$ is given and an offline schedule on $m$ processors exists. In this part all jobs are dense, meaning $2s_j\le w_j$. For any finite slot set $Q$, writing $a_j=|W_j\cap Q|$, the schedule gives $\sum_j(a_j-s_j)_+\le m|Q|$, since each job can skip only $s_j$ slots of its window. This uses the per-job cap even when migration is allowed. Set $B=17m$ and
\[
 F_S(Q)=\sum_{j\in S}(4|W_j\cap Q|-s_j)_+.
\]
We claim $F_S(Q)\le B|Q|$ for every subset $S$ of the input and every $Q$.

\begin{lem}[Simultaneous enlargement]\label{halo}
For every finite $Q\subseteq\mathbb N$ and integer $b\ge1$ there is $E_b\supseteq Q$ of size at most $(2b-1)|Q|$ such that, for every interval $W$ of slots,
\[
 |E_b\cap W|\ge \min(|W|,b|Q\cap W|).
\]
\end{lem}
\begin{proof}
Starting from $Q$, in a round visit every original mark once and insert the nearest still missing nonnegative slot on each side if available. After $b-1$ rounds the result $E_b$ has size at most $(2b-1)|Q|$. For every interval $W$ it has at least $\min(|W|,b|W\cap Q|)$ hits. Indeed, if a slot of $W$ is missing at the end, each visit to a mark of $W$ filled a new slot between that mark and the final gap, inclusive.
\end{proof}
\result{Proof of the cut bound.}For one job write $a=|W\cap Q|$. Then
\[
 (4a-s)_+\le4(a-s)_++2(\min(w,2a)-s)_++(\min(w,4a)-s)_+.
\]
If $4a\le w$ the last term suffices. If $2a\le w<4a$, the middle term is $4a-2s$ and the last is $w-s\ge s$. Otherwise $a>s$ and the last two terms sum to $3(w-s)\ge3s$. Apply ordinary forced work to $Q,E_2,E_4$ to get the claim since $4+2\cdot3+7=17$. This is an inequality on scaled integer scores. No slack is rounded.

\result{A sharp comparison.}This improves the $12m$ bound of \cite[Lemma~7]{bid}. If $s\le2u\le2s$ for each dense job and $u$ is integral, then
\[
 2(a-u)_+\le(\min(w,2a)-s)_++2(a-s)_+ .
\]
For $2a\le w$ use $2u\ge s$. Otherwise $a>s$ and $w+2u\ge3s$. Summing gives a forced-work bound of $5m|Q|/2$ for the modified jobs. By the integral cut criterion \cite[Observation~1]{bid}, capacity $\lceil5m/2\rceil$ suffices.

This ceiling is sharp. Take $m$ jobs on each of $[0,8)$ and $[4,12)$ with demand four, and $2m$ jobs on $[4,8)$ with demand two. The two outer strips serve the first two groups, and the middle strip serves the rest. Halving slack forces $2m+2m+6m=10m$ units into the middle four slots. For odd $m$ rounding the ratio down would fail. The online argument below uses the scaled inequality directly.
\newpage
\section{A price for the current slot}
For a finite set $D$ of slots and integer $z$ define
\[
 \Phi_S(D,z)=\max_{Q\subseteq D}\{F_S(Q)-z|Q|\}.
\]
At slot $t$ use $D=[0,t)$ and $D^+=D\cup\{t\}$. Define
\[
 \Delta_S(z)=\Phi_S(D^+,z)-\Phi_S(D,z),\qquad
 h_S=\max\{z\in\mathbb Z:\Delta_S(z)\ge B\}.
\] The maximum lies in $[-B,B)$, since at $-B$ one can add $t$ to a maximizing past set and at $z\ge B$ both maxima are zero. Here $h_S$ is the largest price at which admitting the current slot adds at least $B$ to the maximum. All data are finite. Outside the capacity promise one can always cap the search at $B+2$.

\result{Dispatch rule.}At each slot start with $S=\varnothing$ and insert every revealed job in decreasing lexicographic order of release, name, deadline and demand. Retain completed and expired jobs in this price calculation. For each $j$ with $t\in W_j$, even if it is complete, offer slot $t$ exactly if $h_{S\cup\{j\}}\ge h_S+2$ at its insertion. Give $j$ its first $p_j$ offers. This determines all actions from the observed prefix, even when the horizon is unknown.

\begin{lem}[Monotonicity]\label{inc}
For fixed $S$, the marginal $\Delta_S$ is nonincreasing in $z$. For fixed $z$ it is nondecreasing under inclusion of job sets.
\end{lem}
\begin{proof}
First $F_S$ is nondecreasing and supermodular. Each term is a convex increasing function of the number of hits in a fixed window. Explicitly, the pair of counts for union and intersection has the same sum and more extreme endpoints than the two original counts. Thus $F_S(A)+F_S(C)\le F_S(A\cup C)+F_S(A\cap C)$. For $z\le z'$ take maximizers $A$ on $D^+$ at $z'$ and $C$ on $D$ at $z$. Test $A\cup C$ on $D^+$ at $z$ and $A\cap C$ on $D$ at $z'$. The sum of the two objectives increases weakly, since the price part gains $(z'-z)|A\setminus C|$. This proves $\Delta_S(z)\ge\Delta_S(z')$.

Next for $S\subseteq T$ take maximizers for $S$ on $D^+$ and $T$ on $D$ at a common price. Test the union for $T$ on $D^+$ and the intersection for $S$ on $D$. The same exchange works because $F_T-F_S$ is nondecreasing. Hence $\Delta_T\ge\Delta_S$ and $h_T\ge h_S$.
\end{proof}
\result{Peak bound.}The total increase during all insertions is at most $2B$, so at most $B$ offers occur in a slot. Every offer is for a distinct job.

\result{Computing the price.}Enumeration suffices. Alternatively maximize the weight of a closed set in a directed graph. A slot has weight $-z$, a job has weight $-s_j$, and an eligible pair has weight four with arcs to both endpoints. A closed set contains both endpoints of every included pair. For fixed chosen slots $Q$, selecting the profitable jobs and all available pairs gives exactly $F_S(Q)-z|Q|$. No efficiency claim is needed.
\newpage
\section{Each job receives enough offers}
Fix $j$. For analysis let $S$ be the fixed set of all input jobs preceding $j$ in the decreasing order. At any $t\in W_j$ it is legitimate to use this entire set for the before-insertion price. Unrevealed members have zero hits through $t$ and contribute zero. This also applies after insertion. Every job in $S\cup\{j\}$ has release at least $r_j$. Slots before $r_j$ contribute the same independent summand $r_j\max(0,-z)$ to both maxima. Thus both prices are unchanged when computed with $D=[r_j,t)$ and $D^+=[r_j,t+1)$, including for negative prices.

Write $\Phi^+(z),\Phi^-(z)$ for these two restricted maxima for $S$, using the larger and smaller domains respectively, and $h=h_S$. For either domain, adding $j$ changes $\Phi(z)$ to
\[
 \max\{\Phi(z),\,\Phi(z-4)-s_j\},
\]
because the domain is contained in $W_j$ and the maximum over subsets commutes with the maximum of the two affine alternatives. Let $A$ maximize $\Phi^+(h)$. If $2|A|\ge s_j$ then
\[
 \Phi^+(h-2)-s_j\ \ge\ \Phi^+(h)\ \ge\ \Phi^-(h+2)+B.
\]
The first inequality tests $A$, the second uses $\Delta_S(h)\ge B$ and the fact that $\Phi^-$ is nonincreasing. Also $\Phi^+(h-2)-s_j\ge\Phi^-(h-2)-s_j+B$ by monotonicity of $\Delta_S$. The maximum of the two past alternatives at $h+2$ is thus at most $\Phi^+(h-2)-s_j-B$. Hence the enlarged job set clears threshold $B$ at $h+2$ and $j$ gets an offer. Consequently a missed offer implies $2|A|<s_j$ for every maximizer, with no tie assumption.

\begin{lem}[Cost of a missed offer]\label{cost}
For $r_j\le u\le d_j$ put
\[
 P(u)=\min_{z\in[-B,B]\cap\mathbb Z}
       \bigl(2\Phi_S([r_j,u),z)+s_jz\bigr).
\]
For $t\in W_j$ without an offer to $j$, the increment $P(t+1)-P(t)$ is at least $2B$.
\end{lem}
\begin{proof}
This potential is nondecreasing by inclusion, starts at $-Bs_j$ and ends at most at $Bs_j$ by testing $z=B$ and the scaled cut bound. If $j$ misses an offer at $t$, every minimizing $z_*$ for $P(t+1)$ satisfies $z_*\le h$. Indeed for $z>h$ testing $A$ shows that the objective at $z$ exceeds that at $h$ by at least $(z-h)(s_j-2|A|)>0$. Evaluating the earlier minimum at $z_*$ therefore gives
\[
 P(t+1)-P(t)\ge 2\Delta_S(z_*)\ge2B.\qedhere
\]
\end{proof}
\result{Exact service.}The number of misses times $2B$ is at most $P(d_j)-P(r_j)\le2Bs_j$. This gives at most $s_j$ missed offers over the entire window, including none for a rigid job. There are at least $w_j-s_j=p_j$ offers. Truncation delivers exact service without increasing peak. The potential uses future jobs only in the analysis and its current terms are unchanged on deleting all unreleased jobs.
\newpage
\section{All jobs and unknown capacity}
\result{Loose jobs.}Use a separate $64m$ pool for the remaining jobs, by earliest deadline first with a fixed lexicographic tie order. This conservative capacity agrees with the slotted loose-job theorem in \cite{bid}. For completeness, we give the workload argument for this case, following the EDF approach of \cite{cms}. Suppose $D$ is the first missed deadline. Restrict attention to jobs due through $D$ in this pool. Write $A(t)$ and $O(t)$ for total work remaining before slot $t$ in this subset, including all unreleased work, for the rule and any restricted feasible offline schedule. We show $A(t)\le O(t)+m(D-t)$ by strong induction through $D$. At zero the work is equal. For $t>0$, if slot $t-1$ ran at least $2m$ subset jobs, use the preceding bound and the offline limit $m$. Otherwise fewer than $2m$ previously released jobs in the subset remain unfinished, since all pending subset jobs then ran. Unreleased work at $t-1$ contributes equally to both totals at $t$. If each remaining old job has at most $(D-t)/2$ work left, the bound follows.

Otherwise some old $i$ has more than $(D-t)/2$ left. Since $p_i\le(D-r_i)/2$, it ran in fewer than $(t-r_i)/2$ slots since release. In every missed slot the processor pool ran $64m$ subset jobs by priority, since $i$ was pending and unexpired. Hence $A(t)\le A(r_i)-2m(t-r_i)$. Using the induction bound at $r_i<t$ and $O(r_i)\le O(t)+m(t-r_i)$ proves the claim. At $D$ the offline remainder is zero, contradicting a miss. This proves exact service with total peak at most $81m$ in the two pools.

\result{Unknown capacity.}At each arrival batch compute the exact minimum feasible peak of all jobs revealed through that batch. One finite method enumerates all choices of distinct eligible slots of the required sizes within the latest revealed deadline. This is a hypothetical rescheduling of the prefix to estimate capacity only. Permanently route the new batch to a separate copy with capacity parameter the least power of two covering that peak. Each used parameter is valid by restricting a witness for the last prefix assigned to it. The largest parameter is less than $2m^*$ on a nonempty instance by monotonicity of the prefix peak and their sum is less than $4m^*$ by the geometric series. The bound is $324m^*$, or $324m$ for any feasible $m$. Empty input uses no processors. This establishes the machine claim without any computational efficiency assumption.

\begin{center}\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lr@{}}
\toprule
Step & Certified upper bound\\
\midrule
Dense jobs, supplied $m$ & $17m$\\
Loose jobs on a separate pool & $64m$\\
Combined machine policy, unknown $m^*$ & $4(17+64)m^* = 324m^*$\\
Energy with arbitrary $q$ & $(9\cdot324+4)\,\mathrm{OPT}$\\
\bottomrule
\end{tabular}
\end{center}
We retain $64m$ to use the verified EDF result in \cite{bid}. The displayed workload proof also works with $4m$, since more than half of the elapsed slots are missed in the last case. The constants in Theorem~\ref{main} refer to the formally checked policy.
\newpage
\section{Power-down scheduling}
Apply the forward direction of \cite[Theorem~2]{bid} with constant $\rho=324$. For clarity we give its construction and accounting. Against any feasible offline schedule fix its area $R$ and starts $U$. Total work $P\le R$. When $q<1$, running each job from release for its demand costs at most $P+q|J|\le2R$. For $q\ge1$ put $b=\lfloor q\rfloor$, so $b\le q<2b$, and partition time into consecutive blocks $[ib,(i+1)b)$. Use three disjoint job classes.

\result{Long jobs.}Jobs with $p_j>b$ run immediately and contiguously, at cost at most twice their combined work $P_1$ because $p_j\ge b+1>q$.

\result{Short jobs without a whole block.}Short jobs whose windows contain no full block are grouped by release block $i$. They lie in blocks $i,i+1$. Run the machine policy independently on each group. Hold its powered count at its running maximum busy count until the end of block $i+1$, then turn it off. A group of minimum peak $m_i$ costs at most $\rho m_i(q+2b)$. Each $m_i$ is at most the number of offline powered runs meeting the two blocks, by looking at a peak slot of the restricted offline schedule. A run of length $L$ meets at most $L/b+2$ consecutive blocks and can enter at most $L/b+3$ group counts. Thus $\sum_i m_i\le R/b+3U$ and group energy is at most $\rho(4R+9qU)$.

\result{Batching whole blocks.}All other short jobs admit a consecutive interval of whole eligible blocks. At a block start, after arrivals, if any unbatched job is at its last eligible index, take all unbatched jobs eligible there. Each job enters a batch by its last index. Pack the batch in a fixed order of job codes consecutively along processor rows of length $b$. Each split job uses disjoint slots on adjacent rows because its length is at most $b$. Power exactly the busy rows in each slot, switching off a partial final row as soon as it empties. For total batch-class work $P_3$ and $N$ batches the cost is at most $(1+q/b)P_3+qN$ by rounding each row count up. Choose one triggering job per batch. Their eligible index intervals are disjoint, since a later trigger eligible at the earlier trigger's last index would already have been taken there. Assign each trigger to any offline powered run executing it. If that run meets blocks $a$ through $c$, a whole eligible block of the trigger has index in $[a-1,c+1]$ because its execution block is either whole or adjacent to a whole eligible block. Hence distinct triggers charged to the run use distinct such indices, at most $L/b+4$. This gives $N\le R/b+4U$.

All three rules are causal. Powering the lowest ranks to the sum of class counts costs at most the sum, by subadditivity of positive increases. The accounting includes any final hold until its specified block end, and also bounds every cost trace stopped at any horizon containing all deadlines. Since $2P_1+3P_3\le3R$, the sum is at most
\[
 (4\rho+5)R+(9\rho+4)qU\le2920(R+qU).
\]
No restriction on the comparator's peak is imposed. The energy ratio is uniform over all nonnegative real wake-up prices.
This proves Theorem~\ref{main}.\nobreak\hfill$\square$
\newpage
\section{Verification and scope}
\result{Formal statements.}The Lean development uses the task, prefix, service, compatibility, and cost definitions in the author's \texttt{PLTR.Online} namespace. Both conclusions quantify over every finite valid input and every horizon containing its deadlines. The policy receives only the current time and visible input, plus the wake price for powered scheduling. A finite prefix search computes the peak needed by doubling.

\begin{center}\small
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical step & Lean declaration in \texttt{Margin}\\
\midrule
Scaled cut inequality & \texttt{demand\_bound}\\
Marginal comparisons & \texttt{deltaAnti}, \texttt{deltaInc}\\
Offers per slot & \texttt{load}\\
Potential growth & \texttt{charge}, \texttt{oneStep}\\
Exact dense service & \texttt{enough}, \texttt{dense\_verified}\\
Known capacity & \texttt{split\_known}\\
Unrestricted machine and energy policies & \texttt{uniform\_machine}, \texttt{uniform\_energy}\\
\bottomrule
\end{tabular}
\end{center}
The energy theorem compares with every feasible powered schedule. To include all terminal holding costs, take a horizon beyond the last two-block hold and extend an offline comparison with zero power. All actions have then ceased. The policy never needs this horizon.

\result{Modeled energy savings.}Take $n\ge1$ jobs released at zero with deadlines $8^i$ and demands $8^i/2$ for $i=1,\ldots,n$. Set $q=b=8^n+1$. Every job belongs to the same two-block group. One processor suffices offline, since consecutive service by increasing deadline completes each job on time. For a job of width $w$, every cut through slot $t$ has at most $t+1$ hits. If $t+1\le w/8$, its score is identically zero, so it cannot raise the price. All shorter jobs have expired by its first possible offer. Thus at most one job runs per slot. The group starts one processor and spends at most $3b$ including its final hold. Immediate simultaneous execution spends $nb+\sum_i8^i/2$. This gives an unbounded improvement over that baseline in the mathematical model. Hardware savings remain unmeasured.

\noindent{\footnotesize Research direction by Daniel Cahill. AI developed the proof, manuscript, formalization and checkers and performed separate reviews. The development builds on Bidlingmaier's formal proofs. This draft has not undergone external peer review.}
\end{document}